\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{thm}{Theorem}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F_2}
\newcommand{\norm}[1]{\lVert #1\rVert}
\begin{document}
\noindent QSPACE-DUALITY-P3 \hfill v1, 31 December 2026
\par\medskip\hrule\bigskip
{\LARGE\bfseries Shared rows in two-point schedules\\[3pt] Compatibility and sharp arithmetic degrees\par}
\medskip
\noindent Atsuo Sadahiro
\paragraph{Abstract.}
Consecutive edges of a schedule inherit the same vector at their common row. We give a finite test for realizing specified groups of proportional squared norms and their scale ranks along a path. Compatibility of consecutive pairs alone can fail. For a feasible labelled path with profile counts $d_i$, scale ranks $\rho_i$ and prescribed rational labels, put $M=\max_i 2^{d_i+\rho_i}(3d_i+2)$. With at least three rows, the maximum degree of the capped radius is $M$ if all rows are selected and $\max(M,2^n)$ otherwise, where $n$ counts blocks. For three or more rows the gap bound $M$ is attained at a unique interior location using rational planar vectors. Examples attain degrees 64 and 128. We also exhibit degree loss at a strict interior minimum.
\section{Problem and relation to prior work}
Use the model of [1] with $n\ge1$ labelled blocks. All row entries, labels and weight coefficients are rational. At fixed mean $x^\top p$ maximize
\[
 T(p)/\sqrt{1+S^2},\quad T(p)=\beta^\top p-\sum_{k=1}^n w_k(q)\norm{V_k(p)},
 \quad V_k(p)=\sum_i p_i v_{ik},\quad S=s^\top p
\]
over probability vectors. Labels increase strictly, slopes are fixed during perturbation, weights are nonnegative affine functions on $0\le q\le1$, and norms are Euclidean. An increasing path of selected rows (knots) joins the extreme labels and prescribes $p=(1-t)e_a+t e_b$ on edge $ab$. Assume nonzero blocks on closed edges, strict support as below and $\tau=\min_i\min_{q\in\{0,1\}}T(e_i)>0$ where the minimum runs over every row and both weight endpoints.

For any entrant $j\notin\{a,b\}$, put $\theta=(x_j-x_a)/(x_b-x_a)$, $c=(1-\theta)e_a+\theta e_b-e_j$, $\delta=c^\top s$ and $W_k=\sum_i c_i v_{ik}$. With $H=1+S^2$ set
\[
 G=c^\top\beta-\sum_k w_k(q)\frac{\langle V_k,W_k\rangle}{\norm{V_k}}
       -\frac{\delta S}{H}T(p),\qquad
 b=c-\frac{\delta S}{H}p .
\]
Require $G>0$ for every test. Write $\deg_{\Q}v=[\Q(v):\Q]$. By [1, Section 1], $R_g$ is the minimum of $G/\norm b_1$ over edges, entrants, $t\in[0,1]$ and $q=0,1$, and $R=\min(\tau,R_g)$ is the capped open-box radius for intercept errors. We use $G$ normalized by $H$ relative to [1]. The empty minimum is $+\infty$. The constructions use unit weights.
\newpage
\subsection*{What changes when two edges share a row?}
For one edge, the relevant arithmetic data are the number $d$ of distinct varying profiles and the rank $\rho$ of the scale classes, defined in Section 2. An individual edge with an entrant has the degree bound
\[
                         m(d,\rho)=2^{d+\rho}(3d+2).
\]
This bound and its single-edge sharpness with free data are due to [1]. The issue here is whether a list of such data can be realized simultaneously, and whether one can force the largest bound to occur at the actual minimum with the labels fixed.

\paragraph{A three-edge obstruction.}
Consider two blocks. On the outer edges only block 1 is fixed, while on the middle edge both are fixed. Give the three edges ranks $0,1,1$. The first edge requires the squared length of block 1 at its right end to be a rational square. The third requires a nonsquare at its left end. Across the middle edge the ratio of the two endpoint lengths is rational, a contradiction. Yet each adjacent pair separately allows a middle edge of rank one. The two pairs require different choices of which class survives. Section 2 identifies the information to retain at each row, even for varying groups with repeated profiles.

\paragraph{Comparison with the earlier schedules.}
For slopes affine in the labels, [3] gives the unrestricted maximum $2^n\max(1,3d-2)$ with $d$ the largest profile count. For general slopes, [1] gives $2^n(3d+2)$ at that level of aggregation and the refinement $m(d,\rho)$ for the uncapped single-edge problem. We use its radius reduction, derivative count and specialization method. For the present problem the prescribed data include the block labels within each group, the entire list of ranks, and every row position. A free extra row cannot be assumed. Theorem 1 gives rational planar realizations. Theorem 2 isolates one edge even when its neighbor tests the same contrast, while blockwise rescaling retains the shared rows. If every row is used, the cap is controlled by the incident types.

\paragraph{Related problems.}
Wendell [4] studies simultaneous tolerances for retaining an optimal basis. Berthold, Heller and Seidel [5] compare stability radii with inverse robustness. Here a single intercept box must preserve an entire prescribed family of optimizers indexed by means and weights.

Bajaj's line-restricted Weber problem [6] also yields a derivative involving inverse square roots. Nie and Ranestad [7] count complex critical points for generic polynomial optimization. Rostalski and Sturmfels [8, Eq.~(3.2)] study a polynomial relation for an optimal value. Our degree concerns the real minimum after rational specialization. Section 8 shows why a unique real optimizer alone does not ensure the maximum degree.

The radical-sign product is a standard elimination device, as in [9, Eq.~(5)]. Likewise, once a finite state and transition relation are known, propagation along a path is a tree constraint problem [10]. The model-specific step is proving that the kernel records exactly the necessary information and lifts to rational vectors without changing the grouping.
\newpage
\subsection*{Radius reduction and the individual test bound}
We include the arguments from [1, Sections 1, 2 and 5] to make the dependence on the earlier single-edge results explicit.

\paragraph{Radius.}
Write $\nu(r)=\sqrt{1+(s^\top r)^2}$ and $F=T/\nu$. For the scheduled mixture $p$, the function $\psi=T-F(p)\nu$ is concave because $T(p)\ge\tau>0$. It vanishes at $p$ and its gradient there satisfies $c_j^\top\nabla\psi(p)=G_j$. For every competitor $r$ at the same mean, the mass and mean equations give
\[
 p-r=\sum_{j\ne a,b}r_j c_j,\qquad
 \nu(r)(F(r)-F(p))\le-\sum_{j\ne a,b}r_jG_j .
\]
If $r\ne p$, at least one such $r_j$ is positive. Under an intercept shift $z$ the gap changes by $b_j^\top z$ (here $b_j$ denotes the whole vector for entrant $j$). Its worst decrease over an open box of radius $r_0$ has supremum $r_0\norm{b_j}_1$. Affinity in $q$ suffices to check both endpoints. For $r_0\le R$ the shifted numerator remains positive and strict gaps give uniqueness. If $R_g<r_0\le\tau$, a shift opposite to the signs of a minimizing test makes that gap negative. By continuity this occurs also at an interior mixture, where $-c_j$ is feasible for a small positive step and gives positive directional derivative. This proves the capped formula.

\paragraph{Degree.}
Put $D=H\norm b_1$ and $g=HG$. A genuine interior sign switch of a component of $Hb$ makes $D'$ jump upward, since each component is at most quadratic and a crossing root is simple. As $g>0$ is smooth, $(g/D)'$ jumps downward, precluding a minimum. Constant cells attaining the minimum therefore reach an original endpoint.

On a cell with fixed signs, $D$ has degree at most two. Over the field $L$ generated by the scale roots, of degree $2^\rho$, grouping the terms gives
\[
 \frac gD=\frac{N+\sum_i M_i/y_i}{D},\qquad y_i^2=Q_i,\qquad
 \deg N\le2,\quad\deg M_i\le3 .
\]
Here $Q_i$ are the $d$ representative quadratics. A fixed direction gives an affine length and constant projection. Write $J(P)=P'D-PD'$. Then $D^2(g/D)'$ equals
\[
 J(N)+\sum_i (Q_iJ(M_i)-Q_i'M_iD/2)/y_i^3 .
\]
The polynomial degrees are at most two and five respectively by leading-term cancellation. Multiply by $\prod_i y_i^3$ and take the product over signs. The result in $L[t]$ has degree at most $2^d(3d+2)$ by growth at infinity. On a nonconstant cell it is nonzero by independence of the radicals. At a stationary coordinate the roots $y_i$ are nonzero, also at conjugates over $L$. Each conjugate tuple contributes a vanishing local factor, counted with multiplicity even at a common coordinate. Thus the same bound applies to the tuple degree over $L$ and hence to the value over $L$. Original endpoints require at most $d$ additional square roots. This proves the stated rational bound.
\newpage
\section{A finite compatibility test}
Let $E=\F^n$ have basis $e_k$ indexed by blocks. An edge type specifies the indices of blocks of fixed direction and a partition of the remaining blocks into $d$ nonempty groups. Within a group the squared norms must be proportional as polynomials in $t$, and between groups they must not be proportional. Put
\[
 U=\operatorname{span}\{e_k:k\text{ fixed}\}
 +\operatorname{span}\{e_i+e_j:i,j\text{ in one group}\}.
\]
Then $\dim U=n-d$. At a knot define $A:E\to\Q_{>0}^{\times}/(\Q_{>0}^{\times})^2$ by $Ae_k=[\norm{v_k}^2]$, using additive notation. The edge type also prescribes $\rho$, the rank of the scale classes in [1, Section 5]. The two endpoint maps coincide on $U$: fixed vectors differ by a positive rational multiple, and each within-group ratio agrees at both endpoints. This common restriction has rank $\rho$, since its generators are the fixed squared lengths and the within-group ratios modulo squares.

Here a direction is fixed if the endpoint vectors are positive multiples. The nonvanishing assumption excludes opposite directions. A type fixes neither the actual vectors nor the numerical proportionality constants. It can be read back from $U$ and $\rho$: membership of $e_k$ identifies fixed blocks, and membership of $e_i+e_j$ for two remaining indices identifies a common group.

\begin{thm}
A list $(U_i,\rho_i)_{i=1}^m$ specified as above is realizable if and only if there exist subspaces $K_0,\ldots,K_m\subseteq E$ satisfying
\[
 K_{i-1}\cap U_i=K_i\cap U_i,\qquad
 \dim(K_i\cap U_i)=\dim U_i-\rho_i .
\]
Rational planar blocks suffice. Feasibility can be tested forward starting from all subspaces and retaining all successors satisfying each transition.
\end{thm}
\begin{proof}
Necessity follows by taking kernels. Conversely realize the kernels by maps into a single copy of $\F^n$. Start with any injection of $E/K_0$ into the target, composed with the quotient map. Given the left map, its restriction to $U_i$ descends to an injection of $(U_i+K_i)/K_i$ into the target. This is well defined and injective since the left kernel on $U_i$ is precisely $K_i\cap U_i$. Extend to $E/K_i$ by completing bases and pull back to $E$. This inductive choice leaves all earlier maps unchanged.

Embed the target using independent classes $[1+l_j^2]$, taking positive integers $l_j$ successively divisible by earlier radicands. The pairwise coprime nonsquares are norms of rational complex numbers $1+\mathrm i l_j$. Products realize all required classes. At the first knot choose each vector as a product representing the prescribed image of $e_k$, using $1$ for the empty product. Copy fixed blocks across each edge. Within a group the change of square class is common, so multiply all current vectors in it by a single rational complex number of that norm class. For a nonzero representative $w$, multiply it by $(j+\mathrm i)^2$ for a positive integer $j$ avoiding the finitely many zeros of the real and imaginary parts. This preserves the norm class. A nonzero rational scalar now sets the real part to any prescribed integer greater than one, distinct across groups. The normalized profiles are $|1-t+tz|^2$ for multipliers $z$. Their linear coefficients distinguish the groups. Nonreal multipliers give nonvanishing and rotation. In this construction their moduli exceed one, so each rotating profile has unequal endpoint values.
\end{proof}
\newpage
\section{Sharpness with prescribed row locations}
\begin{thm}
Fix rational labels, the selected knots, and a feasible path of types for $n\ge1$. Let $l$ count unselected rows. If $m+l\ge2$, write
\[
 M=\max_i 2^{d_i+\rho_i}(3d_i+2).
\]
Over rational data of these types the sharp maxima are
\[
 \max\deg_{\Q}R_g=M,\qquad
 \max\deg_{\Q}R=
 \begin{cases}M&l=0,\\\max(M,2^n)&l>0.\end{cases}
\]
Planar blocks and unit weights suffice. When $m+l\ge2$, degree $M$ can be attained below the cap at a unique edge and interior coordinate with positive second derivative (weight endpoints may tie). For $m=1,l=0$ there is no entrant and the maximum degree of $R=\tau$ is $2^{d_1+\rho_1}$.
\end{thm}
Section 1 gives the individual bound following [1]. At a knot incident to edge $i$, the class map has rank at most $\rho_i+d_i$ by restriction to $U_i$. Thus a knot residual has degree at most $2^{\rho_i+d_i}$. At a skipped row the corresponding bound is $2^n$. Minima select actual candidates.

\paragraph{Choosing a competitor.}
For $m\ge2$ orient the path so a maximizing edge has a successor (reflection preserves barycentric coordinates). Normalize labels so this edge runs from $-1/2$ to $1/2$, followed by a knot at $1/2+r$, $r>0$. Write $u=t-1/2$ on the chosen edge. For its test against this third knot, and the reverse test on the successor against the first knot, the contrasts are positive multiples of
\[
 c=(-r,1+r,-1),\qquad a=\norm c_1=2(1+r).
\]
Rescaling a contrast preserves the ratio. Prescribe knot slopes
$s(x)=3x-(h/r)(x-1/2)_+$, $h>0$, so $\delta=h$ for this contrast. Use knot intercepts $B+Cx$ on the chosen edge, with a drop of $A/r$ in the interpolant slope at $1/2$ and drops of $J$ at every other internal knot. Then $c^\top\beta=A$. Interpolate slopes at skipped labels and set skipped intercepts a distance $J$ below the interpolant.

If the chosen edge originally comes last, construct on the reversed list with negated labels and then undo the reflection. This sends $t$ to $1-t$ and preserves all type data. On the successor the unscaled contrast equals $c/r$.

For $m=1,l>0$, choose any skipped row as entrant. Use the same normalized edge and its ordinary contrast, so $a=2$. Put $s=3x$ and $\beta=B+Cx$ everywhere except that the chosen entrant loses $h$ in slope and $A$ in intercept, and other entrants lose $J$ in intercept.
\newpage
\paragraph{Separating the minimum.}
Use Theorem 1. The unequal endpoint values exclude proportionality to $H=1+9u^2$ on the chosen edge. Ensure each rotating block has $W_k\ne0$ for the chosen contrast. In the multiple-edge case multiply all vectors from the third knot onward by one common positive rational number outside a finite set. On the crossing edge this replaces every multiplier by the same positive multiple of itself, preserving distinct real parts among rotating groups and all class data. Each $W_k$ depends affinely on this scalar with nonzero vector coefficient, excluding at most one value. With one edge simply choose skipped vectors freely. Use arbitrary nonzero rational vectors at remaining skipped rows. Finally scale each entire block independently by a small positive rational $z_k$. Below $V_k,W_k$ denote the vectors \emph{before} this final scaling.

Set $A=4,C=0,B=2/h$. First consider the limit $h\to0^+$, $z_k\to0^+$ for fixed $J$. For every test the projection tends uniformly to zero by Cauchy--Schwarz. Its slope discrepancy is a fixed multiple of $h$, so the only surviving slope correction is from $B$, bounded independently of $J$. Denominators tend uniformly to positive contrast norms. Apart from the chosen test and its possible reverse, each intercept excess contains a strictly positive multiple of $J$. Indeed extrapolating to another knot crosses at least one internal slope drop of size $J$ unless the only crossed drop is the distinguished one. A skipped entrant loses $J$ and the concave interpolant lies below every extended chord in the multiple-edge case. Thus for large fixed $J$ all these other limiting ratios exceed $6/a$.

The chosen ratio tends uniformly to $(4-2S/H)/a$, with $S=3u$. Its minimum $3/a$ occurs at $u=1/3$. At both endpoints and throughout the reverse test the limit is at least $(4-12/13)/a$, since on the successor the limiting $S$ starts at $3/2$ and increases. The cap diverges. Hence small rational $h,z_k>0$ give strict support and an interior global minimum on the chosen edge. The inequalities comparing the trial point to the endpoints and competitors persist on an open box in $A,B,C,z_k$ with $h$ fixed.

On this edge $|hS/H|\le h/2$, so $h<2\min_{c_i\ne0}|c_i|$ preserves signs. Put $\lambda=2$ for the three-knot contrast and $\lambda=0$ for a skipped entrant on a single edge. Then
\[
 D=H\norm b_1=aH-hS(\lambda u+{\bf1}_{\lambda=0}),\]\[
 f=\frac{HA-hS(B+Cu)+\sum_k z_k(hS Q_k-H\langle V_k,W_k\rangle)/\sqrt{Q_k}}{D},
\]
where $Q_k=\norm{V_k}^2$. Choose $h$ also avoiding common roots of $D$ with any rotating profile. Each nonreal root excludes at most one value.
\newpage
\paragraph{Uniqueness in the construction.}
On the chosen edge convergence holds in $C^2$: after $hB=2$ the formula extends smoothly to $h=z_k=0$ using the unscaled nonvanishing profiles. The limit has second derivative $9/a$ at $1/3$. On a small closed neighborhood the second derivative stays positive, and outside it compactness gives a strict value gap. Both properties persist after shrinking the parameter box. In particular the unique minimum is nondegenerate.

\paragraph{Pole count.}
Write $d,\rho$ for the chosen type. Index one representative per rotating group first and put $y_i^2=Q_i$ for $i\le d$. The field $L$ generated by fixed lengths at the left knot and square roots of within-group ratios has degree $2^\rho$. Put
$K=L(A,C,z_1,\ldots,z_n)$ with independent parameters. On the smooth projective curve of $\mathcal T=K(u,y_1,\ldots,y_d)$ solve $D^2f'=0$ for $B=B_*$. Its coefficient is
\[
 -3h(a-(9a-3h\lambda)u^2).
\]
Take $h$ so small that $9a-3h\lambda>4a$. At each of the two real zeros the $C$ coefficient is $-hSD\ne0$, giving simple poles. At a rotating root the scalar $\langle V_k,W_k\rangle$ is nonzero: it is real affine and cannot vanish identically since the two affine coefficients span the plane and $W_k\ne0$. Also $H,D$ do not vanish there. Thus the independent $z_k$ coefficient contributes a pole of order three since $(1/y_i)^\prime=-Q_i^\prime/(2y_i^3)$ and $y_i$ is a local parameter. Algebraic independence of the $z_k$ prevents cancellation within a group. Fixed blocks have affine positive length on the edge and their projection simplifies to a constant. There are no other finite poles. At infinity each $y_i$ grows linearly and $D$ is quadratic. Thus $f$ is regular, $D^2f'=O(u^2)$ and $B_*$ has no pole.

Distinct rotating representatives have disjoint simple roots, giving independent square classes over algebraically closed constants. The projection to $u$ has degree $2^d$, with $2^{d-1}$ geometric points above each of the $2d$ branch values if $d>0$. For $d=0$ the curve is rational with just the two simple poles. The degree of the pole divisor gives
\[
 [\mathcal T:K(B_*)]=2^d(3d+2).
\]
\paragraph{Recovering the critical value field.}
Set $F=\Q(A,B_*,C,z_1,\ldots,z_n)$ and $v=f|_{B=B_*}$. The displayed parameters are independent since $B_*$ is nonconstant. Their partial derivations extend uniquely through separable algebraic extensions and preserve $F(v)$ by implicit differentiation. Stationarity cancels the motion of $u$, so
\[
 u=\partial_C v/\partial_B v,\quad \partial_Bv=-hS/D,\qquad
 \partial_{z_k}v=\frac{hS Q_k-H\langle V_k,W_k\rangle}{D\sqrt{Q_k}}.
\]
The last numerator is nonzero for rotating blocks by the root test above. For fixed blocks write $V_k=p(u)v_0$ with $p$ affine and positive. After cancellation, vanishing would require $H$ to divide $Sp$, impossible. Dividing by the nonzero derivatives recovers all lengths, hence $y_i$, fixed lengths at the left knot and all within-group ratios. The constant extension contributes $2^\rho$ because the parameters are independent over $L$. Hence $F(v)=\mathcal T$ and $[F(v):F]=2^\rho 2^d(3d+2)$.
\newpage
\paragraph{Specialization on the minimizing branch.}
Let $p$ be the monic minimal polynomial of $v$ over $F$, with the $B$ parameter now written as an indeterminate. Clear its coefficient denominators to obtain a polynomial $P$. Exclude their zeros and the discriminant locus. With $h$ fixed put
\[
 b_0(u)=-3h(a-(9a-3h\lambda)u^2),\qquad D^2 f'=b_0 B+b_1 .
\]
At each zero of $b_0$ on the edge, $b_1=0$ on any sheet is a proper affine condition in $A,C,z_k$ because its $C$ coefficient is $-hSD\ne0$. The coordinates and sheet values there are algebraic. Norms to $\Q$ of these nonzero linear polynomials exclude the exceptional cases by finitely many proper rational hypersurfaces.

Substitute $B=-b_1/b_0$ into $P(A,B,C,z,f)$, including the $B$ inside $f$. The result is zero in $\mathcal T$. After simplifying fixed blocks, denominators involve only constants, $b_0,D$ and the rotating roots. Clear them and reduce powers by $y_i^2=Q_i$ for each representative. Independence over $K(u)$ makes every squarefree coefficient identically zero. Hence every remaining real interior stationary point on the positive sheet satisfies the specialized equation. For $d=0$ the basis is just $1$.

By [2, Proposition 3.3.5 and Theorem 3.5.3] as used in [1, Section 4], degree loss and the excluded loci form a thin exceptional set of rational parameters. Avoid it by local opens at finitely many finite places and use weak approximation to meet any smaller real box at the same time. The resulting rational specializations are dense in the construction box. Each retains degree $M$ at the actual minimum, below the cap. Parameter differentiation was only used before specialization.

\paragraph{Cap attainment.}
If a skipped row exists, use zero slopes and give that row vectors $(1,l_j)$ with independent squared classes as in Theorem 1. Choose its rational intercept giving residual in $(0,1)$. Fix remaining vectors and give other skipped rows fixed intercepts with residuals above 1. Choose strictly concave knot intercepts with drops large enough to make all knot-entry ratios exceed 1, then raise all knots equally until their residuals and all skipped-entry ratios exceed 1. The chosen residual has $2^n$ distinct conjugates.

For one edge without entrants, choose a map of rank $\rho_1$ on $U_1$ extending by $d_1$ independent classes on a complement. Use this map at both knots in Theorem 1. With zero slopes, unit weights and suitable rational intercepts the left residual determines the cap. In the multiquadratic field any nonidentity automorphism flips at least one positive length and leaves or negates each other length, so it changes the sum. This gives degree $2^{\rho_1+d_1}$.

\paragraph{All rows selected.}
Take labels $0,1,2$, slopes $(-3/2,3/2,9/2-h)$, intercepts $(2000,2000,1996)$ and vectors $h(2,-1/2),h(2,1/2),h(2,1/2)$ with $h=1/1000$. Here $a=4$, $Q=4+u^2$, $N=4H-2S$, $P_0=h(hSQ-Hu)$ and $f=(N+P_0/\sqrt Q)/D$. For both edges a lower bound when $|S|/H\le x$ is
$(4-2x-h-3h^2/2)/(4+h/2)$. Use $x=1/2$ globally and $6/13$ at the first endpoints and on the successor. Thus $R>0.7$, competitors exceed $0.76$ and $f(1/3)<0.75004$.

With $J(g)=g'D-gD'$, $L_0=J(N)$ and $K_0=QJ(P_0)-uP_0D$, stationarity gives $L_0 Q^{3/2}+K_0=0$. The script \texttt{full.py} eliminates $u$ between $L_0^2Q^3-K_0^2=0$ and $(zD-N)K_0+P_0L_0Q=0$. The resultant is irreducible of degree ten up to a scalar. Its only root in $(0.7,0.75004)$ lies in $(0.7500216,0.7500217)$.
\newpage
\section{Checks and limitations}
\paragraph{Pairwise compatibility fails.}
With two labelled blocks prescribe $U_1=U_3=\langle e_1\rangle$, $U_2=E$ and ranks $(0,1,1)$. On the outer edges block 1 is fixed and block 2 rotates. Both are fixed on the middle edge. Each consecutive pair is feasible: the middle map can kill $e_1$ for the left pair or send it to a nonzero class for the right pair. But the whole middle edge preserves that map, so it cannot do both.

The script \texttt{paths.py} enumerates the five possible subspaces and their ten rank-labelled types. It compares the kernel recursion with direct propagation of all sixteen linear maps $\F^2\to\F^2$ and checks equality of the reachable terminal kernels for every list.
\begin{center}
\begin{tabular}{rrrr}
\hline
Edges & Lists & Feasible & Pairwise feasible but impossible\\
\hline
1&10&10&0\\
2&100&76&0\\
3&1000&586&12\\
4&10000&4498&204\\
\hline
\end{tabular}
\end{center}
These counts distinguish labelled groups, even when the pairs $(d,\rho)$ agree.

\paragraph{Three-block realization check.}
For each of 15 group patterns and each of 512 possible left maps over $\F^3$, \texttt{lift.py} enumerates the right maps agreeing on $U$ and compares their kernels with the intersection rule. The rank is forced by the left map. Of $15\cdot512\cdot16=122880$ candidate transitions to right kernels, 55,592 pass. For each accepted transition the script constructs one pair of planar rows using norm classes $2,5,101$ and checks the endpoint maps, normalized profiles and scale rank by integer arithmetic.

\paragraph{A shared-row witness.}
Extend Appendix A of [1] to labels $0,1,2,3$ with knots $0,2,3$, intercepts $(10,6,10,4)$ and slopes $(-1/2,-1/1000,1/2,1)$. The single unit-weight block has rows
\[
 (2,-1/2),\quad(3/2,0),\quad(2,1/2),\quad(2,1/2).
\]
The types are $(1,0)$ and $(0,1)$ since the last squared length is $17/4$. On edge $02$ entrant 1 gives the original degree-ten value $R\simeq1.74992223810648<7/4$. The other three tests have lower bounds
\[
 47/24,\qquad 2-\sqrt{17}/102,\qquad
 19990/8001-5000\sqrt{17}/136017 ,
\]
in order $(02,3),(23,0),(23,1)$. Use $|S|/H\le1/2$, $T\le10$ and $\norm b_1\le\norm c_1+|\delta|/2$. In the first test the projection is at most $1/8$; in the last two it is constant. All bounds and $\tau$ exceed $7/4$. The script \texttt{example.py} rechecks the critical polynomial and the real branch.

Theorem 2 varies the numerical data. It does not assert sharpness with slopes or block lengths fixed in advance.
\newpage
\section{A degree-64 radius with three selected rows}
Retain the three labels, slopes and intercepts of the all-selected example in Section 3. For $b=2,3$ use blocks with rows $h(b,-1/2),h(b,1/2),h(b,1/2)$, and add the constant block $h(1,1)$. All weights are one. The edge types $(d,\rho)$ are $(2,1)$ and $(0,3)$, the latter from classes $17,37,2$. The predicted maximum is $64$. We verify attainment without appealing to generic specialization.

On the first edge put $S=3u$, $H=1+S^2$, $Q=u^2+4$, $U=u^2+9$. Use integer-scaled polynomials local to this section:
\[
 D=4000H-2uS,\quad N=10^6(4H-2S),\quad M_q=Sq-1000Hu .
\]
Both rotating discrepancies are $h(0,1)$ and the constant discrepancy vanishes. Hence
\[
 f=\frac{N+\sqrt2 S+M_Q/\sqrt Q+M_U/\sqrt U}{1000D}.
\]
The sum of lengths is below $9h$ and the sum of discrepancy lengths is $2h$. For either edge, $|S|/H\le w$ gives a lower bound $(4-2w-2h-9h^2/2)/(4+h/2)$ using the local slope mean. This exceeds $0.7$ globally and $0.76$ at the first endpoints and on the successor. The cap exceeds one and $f(1/3)<0.751$.

\paragraph{Stationary coordinate.}
Set $J(g)=g'D-gD'$, $K_q=qJ(M_q)-uM_qD$ and
\[
 Z=J(N)+\sqrt2 J(S),\quad X=K_Q/Q^{3/2},\quad Y=K_U/U^{3/2}.
\]
Stationarity gives $Z+X+Y=0$. Define $A,C$ by
\[
 A+\sqrt2 C=(QU)^6\big((Z^2+X^2-Y^2)^2-4Z^2X^2\big).
\]
The primitive part $P$ of $A^2-2C^2$ has degree 64. Its squarefree reductions modulo 19 and 37 have factor degrees $(4,60)$ and $(2,8,16,38)$ respectively. No common subset sum lies in $[1,32]$, proving irreducibility over $\Q$.

\paragraph{Value degree.}
In $\Q[u]/(P)$ recover $\sqrt2=-A/C$, then $X=(Y^2-X^2-Z^2)/(2Z)$ using the rational squares, and $Y=-Z-X$. Replace $1/\sqrt Q$ by $QX/K_Q$ and similarly for $U$. Modulo $1000003$ the leading coefficient of $P$ survives and all required inverses exist, certifying the rational operations. The rows of coefficients of $1,f,\ldots,f^{63}$ in ascending powers of $u$ have determinant $924870$ modulo this prime. Hence the powers are independent over $\Q$ and the radius has degree 64.

The script \texttt{mixed.py} also bisects the edge with outward interval bounds on $Z+X+Y$. Of the two surviving intervals at radius $2^{-65}$, one gives values above $0.751$. The other gives $|R-0.749994599409333666|<10^{-18}$.
\newpage
\section{Degree 64 from a within-group ratio alone}
Keep the scalar data and unit weights of Section 5. Write $a_\pm=(2,\pm1/2)$, $b_\pm=(3,\pm1/2)$ and $E(x,y)=(x-y,x+y)$. The following entries are vectors divided by $h=1/1000$.
\[
\begin{array}{c|ccc}
 \text{row}&1\text{st block}&2\text{nd block}&3\text{rd block}\\\hline
 0&a_-&b_-&E a_-\\
 1&a_+&b_+&E a_+\\
 2&a_-&b_-&E(26/17,47/34)
\end{array}
\]
The last input to $E$ is the reflection of $a_-$ across the line through $a_+$. It preserves the squared-length profile on the second edge while changing the contrast. On each edge all three blocks rotate and their squared lengths divided by $h^2$ are $Q,U,2Q$ in the local centered coordinate. Thus both types are $(2,1)$ with scale class $[2]$ entirely from the first and third blocks. The contrasts divided by $h$ are $(0,2),(0,2),E(8/17,2/17)$. Their lengths sum to less than 5 and the block lengths sum to less than $9h$ before rescaling by $1/h$. The lower bound of Section 5 with $5h$ replacing $2h$ still exceeds $0.76$ on the successor and at the first endpoints, and exceeds $0.7$ everywhere. The cap exceeds one.

\paragraph{The first edge.}
Multiply $N,D$ of Section 5 by 17, using these new values also in $J$. Put
\[
 M_q=17(Sq-2000Hu),\quad F=17SQ-1000H(16+2u),\quad
 f=\frac{N+(M_Q+\sqrt2 F)/\sqrt Q+M_U/\sqrt U}{1000D}.
\]
In particular $f(1/3)<0.751$. Define $K_q$ as before, $B=QJ(F)-uFD$ and
\[
 Z=J(N),\qquad X=(K_Q+\sqrt2 B)/Q^{3/2},\qquad Y=K_U/U^{3/2}.
\]
Use the same norm identity for $A,C,P$ as in Section 5. Now $X^2$ belongs to $\Q(\sqrt2)(u)$, so recover $\sqrt2=-A/C$ first. The degree-64 polynomial $P$ has squarefree factor degrees $(18,46)$ modulo 13 and $(2,4,58)$ modulo 29. No common proper factor degree at most 32 is possible. Recover $X,Y$ as before with $1/\sqrt Q=QX/(K_Q+\sqrt2 B)$. All inversions succeed modulo $1000003$, where the determinant for the value powers is $922025$. Thus $[\Q(R):\Q]=64$.

\paragraph{Selecting the minimum.}
The script \texttt{group.py} checks the profiles and numerator from the row coordinates. Interval bisection for $Z+X+Y$ leaves two intervals of radius $2^{-65}$. Each has opposite endpoint signs and a derivative of constant strict sign throughout. The negative coordinate gives a value above $1.25$. The positive coordinate $u\simeq0.333432380509529237$ is the unique minimizing location, with
\[
 |R-0.749755090082749290|<10^{-18}.
\]
\newpage
\section{Two independent scales and a degree-128 radius}
Add a fourth block $h(1,2)$ at every row of Section 6, again with unit weight. Its contrast is zero. Its squared length contributes class $[5]$, independent of $[2]$ from the rotating pair since $2,5,10$ are nonsquares. Both edges have $(d,\rho)=(2,2)$, so the bound is $16\cdot8=128$. With $I=17S$ and the scaling of Section 6, replace $N$ in the value by $N+\sqrt5 I$ and take $Z=J(N)+\sqrt5 J(I)$. Keep $X,Y$ unchanged.

\paragraph{The minimizing branch.}
The sum of lengths is below $11h$. The bound $(4-2w-5h-11h^2/2)/(4+h/2)$ exceeds $0.7$ for $w=1/2$ and $0.76$ for $w=6/13$. The cap exceeds one, and $f(1/3)<0.751$. On the first edge, interval bisection of $Z+X+Y$ leaves exactly two intervals of radius $2^{-65}$. Each has opposite endpoint signs and a derivative bounded away from zero. The negative root gives a value above $1.25$. The unique minimizing location is $u\simeq0.333432380589255335$, with
\[
 |R-0.749755369614535378|<10^{-18}.
\]

\paragraph{A certificate over the scale field.}
Set $r=\sqrt2$, $s=\sqrt5$ and $L=\Q(r,s)$. Write
\[
 \Phi=(QU)^6((Z^2+X^2-Y^2)^2-4Z^2X^2)=A+Cr+Es+Wrs .
\]
The four integer polynomials on the right have maximum degree 32. At 41 take $r\mapsto17$, $s\mapsto13$. The four sign choices give pairwise coprime reductions:
\[
\begin{array}{c|rrrr}
 (r,s)&(17,13)&(17,-13)&(-17,13)&(-17,-13)\\\hline
 \text{leading coefficient}&31&40&31&40\\
 \text{factor degrees}&32&2,4,26&14,18&2,6,11,13
\end{array}
\]
For the first reduction $g$, the script checks $u^{41^{32}}=u\bmod g$ and $\gcd(g,u^{41^{16}}-u)=1$. Thus $g$ is irreducible. Both roots lift by Hensel's lemma, embedding $L$ into $\Q_{41}$. The leading coefficient is a unit, so reduction proves irreducibility over $L$. Its four conjugates are nonassociate by the table. Galois transitivity forces their product to be irreducible over $\Q$ up to a scalar. Its primitive part $P$ has degree 128.

\paragraph{The value generates the field.}
Write $(A+Es)^2-2(C+Ws)^2=a+bs$ with $a,b\in\mathbb Z[u]$. At the chosen root recover $s=-a/b$, then $r=-(A+Es)/(C+Ws)$. Recover $X,Y$ and the value as in Section 6. The script \texttt{both.py} verifies that the degree of $P$ survives modulo $1000003$ and all denominators are units in the reduced quotient. The coordinate matrix of $1,f,\ldots,f^{127}$ has determinant $737266$ modulo this prime. Consequently $[\Q(R):\Q]=128$.
\newpage
\section{Boundary cases and specialization checks}
All blocks in this section are constant across the rows, with unit weights. Thus $d=0$ and the projection terms vanish. Set $h=1/1000$. For three selected rows use the normalized labels $-1/2,1/2,1/2+r$ and the slopes and intercepts of Section 3 with $A=4$. Write $Y$ for the sum of the lengths. The chosen ratio is $N/D$, where
\[
 N=4H-hS(B-Y+Cu),\qquad D=aH-2huS,\qquad a=2(1+r).
\]
On the successor the contrast is rescaled to the same $c$. In these three-knot examples $0<T\le2001$ everywhere and $\tau>1.3$. Thus $4-hST/H>0$, and at both endpoints and on the successor the ratio is at least
$(4-2001h\cdot6/13)/(a+h/2)$.

\paragraph{An unequal terminal gap.}
Let $r=1/4$, $B=2000$, $C=0$ and use vectors $(1,1),(1,2)$. Both edges have $\rho=2$. The preceding bound exceeds $1.21$. Since $3<Y=\sqrt2+\sqrt5<4$, $D/H\le a$ gives a lower bound strictly above $1.2006$ on the first edge, while $f(1/3)<1.201$. At the interior minimum $v$, the polynomial $N-vD$ has a double zero. Thus
\[
 9h^2(2000-Y)^2-4(4-av)\big(36-(9a-6h)v\big)=0 .
\]
The resultant with $Y^4-14Y^2+9$ in $Y$ is irreducible of degree eight up to a scalar, with one root in $(1.2006,1.201)$. Reflection gives a rightmost minimizing edge.

\paragraph{Degree loss with strict interior attainment.}
Use $r=1$, $B=2001$ and a single vector $(1,0)$. The competing bound exceeds $0.76$ and $f(1/3)<0.76$ for both choices below. At $C=0$ the discriminant of $N-vD$ in $u$ gives the irreducible equation $5999v^2-11999v+5625=0$. At $C=3/2$ instead,
\[
 N-\tfrac34D=(3u-1)^2 .
\]
In both cases the minimizing coordinate is unique, since a nonzero quadratic cannot have two distinct double roots. The degree drops from two to one with the same type and labels.

\paragraph{A stationary point outside the solved chart.}
For a single edge with midpoint entrant retain the unit vector, $A=4,B=2001,C=0$. Now $N=4H-2S$ and $D=2H-hS$. The identity
\[
 \frac ND-\frac6{4-h}=\frac{(4-4h)(3u-1)^2}{(4-h)D}
\]
gives $R=2000/1333$ at $u=1/3$, where the coefficient of $B$ in $D^2 f'$ vanishes. This explains the exclusions in Section 3. Moving the entrant to fraction $1/17$ and setting $C=1$ preserves signs since $1/17>h/2$. Now $N$ loses $huS$ and $D$ is unchanged. The trial value at $1/3$ is below $1.51$. Both endpoints exceed $1.51$. The discriminant gives the irreducible equation $47999997v^2-191980000v+179984000=0$.

The script \texttt{audit.py} checks these identities and the separation coefficients on 1,638 layouts (65,070 tests), including 360 reflections. It uses two to five edges with successive gaps in $\{1,2,4\}$ and one skipped label per gap.
\newpage
\section*{References}
\begin{enumerate}
\item A. Sadahiro. \emph{Stability radii for two-point schedules with unrestricted row slopes}. Hexagon submission 2612.13304, v1 (2026), Sections 1--5 and Appendix A.
\item J.-P. Serre. \emph{Topics in Galois Theory}. Second edition, 2007, Proposition 3.3.5 and Theorem 3.5.3.
\item A. Sadahiro. \emph{Sharp algebraic degree of uniform stability radii for two-point schedules}. Hexagon submission 2612.13236, v1 (2026).
\item R. E. Wendell. The tolerance approach to sensitivity analysis in linear programming. \emph{Management Science} 31 (1985), 564--578. doi:10.1287/mnsc.31.5.564.
\item H. Berthold, T. Heller and T. Seidel. A unified approach to inverse robust optimization problems. \emph{Mathematical Methods of Operations Research} 99 (2024), 115--139.\newline doi:10.1007/s00186-023-00844-x.
\item C. Bajaj. The algebraic degree of geometric optimization problems. \emph{Discrete \& Computational Geometry} 3 (1988), 177--191. doi:10.1007/BF02187906.
\item J. Nie and K. Ranestad. Algebraic degree of polynomial optimization. \emph{SIAM Journal on Optimization}. doi:10.1137/080716670. arXiv:0802.1233.
\item P. Rostalski and B. Sturmfels. Dualities in convex algebraic geometry. arXiv:1006.4894.
\item J. Nie, P. A. Parrilo and B. Sturmfels. Semidefinite representation of the $k$-ellipse.\newline arXiv:math/0702005.
\item R. Dechter and J. Pearl. Network-based heuristics for constraint-satisfaction problems. \emph{Artificial Intelligence} 34 (1987), 1--38. doi:10.1016/0004-3702(87)90002-6.
\end{enumerate}
\subsection*{Reproducibility}
From the directory containing \texttt{main.tex}, run \texttt{python anc/run.py} with assertions enabled. The scripts and expected logs are in \texttt{anc/}. Tested with Python 3.12.16, SymPy 1.14.0 and python-flint 0.9.0.
\begin{center}
\begin{tabular}{lll}
\hline
Section & Script & Check\\\hline
4 & \texttt{lift.py} & Three-block transition and realization\\
4 & \texttt{paths.py} & Kernel versus map propagation\\
4 & \texttt{example.py} & Extension of [1, Appendix A]\\
3 & \texttt{full.py} & Degree ten with all rows selected\\
5 & \texttt{mixed.py} & Fixed scale, degree 64\\
6 & \texttt{group.py} & Within-group scale, degree 64\\
7 & \texttt{both.py} & Two scales, degree 128\\
8 & \texttt{audit.py} & Boundary cases and gap coefficients\\
3, 5--7 & \texttt{rows.py} & Direct interval checks from row data\\\hline
\end{tabular}
\end{center}
For Sections 5--7 the value-power determinants modulo a second prime, $1000033$, are respectively $538285$, $288115$ and $141969$. The script \texttt{rows.py} computes the ratio and its derivative directly from the input rows using rational intervals and integer square roots. For Sections 5--7 it reuses only the positive-coordinate brackets from the logs, checking opposite derivative signs and the stated value bounds. This local check supplements the global comparisons.

The finite checks concern the stated instances. The path realization and sharpness arguments in Sections 2 and 3 do not depend on enumeration.
\end{document}